\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{graphicx}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\newcommand{\SP}{\operatorname{sp}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Fp}{\mathbb F_p}

\hypersetup{pdftitle={Simple prime divisors of prescribed order and multiplicative fibres of Frey curves},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[Simple prime divisors and Frey curves]{Simple prime divisors of prescribed order and multiplicative fibres of Frey curves}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\def\@@and{and}

\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}
\begin{abstract}
For coprime integers $a>b>0$ and $n\ge87$, the product of the primes occurring with exponent one in each of the integers $a^n\pm b^n$ exceeds $e^{-7.422}a^{0.1372n}$. The Lean proof of this bound uses the cyclic height inequality and two roots of opposite sign. By isolating the contributions from proper divisors of the prescribed order, we obtain explicit bounds for a product of primitive prime divisors. In a family of Frey curves these primes give rise to fibres of type $I_2$ with both tangent lines defined over the residue field.
\end{abstract}
\maketitle
\section{Statements of the results}
Throughout this note $a,b$ are coprime integers with $a>b\ge1$. We use natural logarithms and exact decimals. The letters $p,\ell$ denote primes, $v_p$ is the exponent of $p$, $\Fp=\mathbb Z/p\mathbb Z$ and $\varphi$ is Euler's totient function. We write $[S]$ for the indicator of a statement $S$. For $J\ge1$ put
\[
 \SP(J)=\prod_{v_p(J)=1}p,\qquad
 P_r=\prod_{\substack{p\nmid 2ab,\ \ord_p(a/b)=r\\v_p(a^r-b^r)=1}}p .
\]
For $r\ge1$ and primes dividing neither base, we write $\ord_p(a/b)$ for the multiplicative order of $ab^{-1}$ in $\Fp^\times$. An empty product equals $1$. If $p\mid P_{2n}$ then $p\mid a^n+b^n$ and $p\nmid a^n-b^n$.

\begin{thm}\label{t:sp}
For both signs and every $n\ge87$ we have
\begin{equation}\label{eq:sp}
 \log\SP(a^n\pm b^n)>0.1372\,n\log a-7.422 .
\end{equation}
\end{thm}

\begin{thm}\label{t:rank}
Let $n=2^u m\ge87$ with $m$ odd. Take $r=2n$, or alternatively $r=n$ when $n$ is odd. With $B(1)=1$ and $B(m)=2^{\omega(m)-1}$ for $m>1$, where $\omega$ counts distinct prime factors, we have
\begin{equation}\label{eq:rank}
 \log P_r >
 \left[\left(\frac{\varphi(m)}m-0.8628\right)n-B(m)\right]\log a-7.422 .
\end{equation}
In particular, the following bounds hold uniformly in the bases.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Exponent & Condition on $m$ & Conclusion\\
\midrule
$n\ge256$ & $m=1$ or $m=\ell^j$, $\ell$ prime $\ge11$, $j\ge1$ & $P_r>a^{n/2000}$\\
$n\ge1024$ & $\varphi(m)/m\ge0.88$ & $P_r>a^{n/250}$\\
\bottomrule
\end{tabular}
\end{center}
\end{thm}

\noindent Thus $r$ ranges over all sufficiently large orders, although positivity of the right-hand side depends on the odd part of the order. The bounds concern the product. An individual factor may be much smaller. Section~\ref{s:geom} explains the geometric consequence. Our criterion uses the multiplicative order of an element of a finite field. The order of a rational torsion point in \cite{PG01} and the orbital criterion in \cite{PG02} concern different questions.

\medskip
\noindent\textbf{Example.} For $a=2$, $b=1$ and $n=1024$, the multiplicative order of the larger base modulo every prime divisor of $2^{1024}+1$ is $2048$. Thus \eqref{eq:sp} gives $P_{2048}>2^{129}$. In Section~\ref{s:geom} we identify one of the fibres contributing to this product.

\section{The contribution of a simple prime divisor to the height}
A primitive triple $(A,J,C)$ consists of three pairwise coprime positive integers, one of which is the sum of the other two. A positive integer is $k$-full if every positive exponent in its prime factorisation is at least $k$. This includes the integer one. Put $H=\log\max(A,J,C)$.

\begin{lem}\label{l:height}
If $A$ is $64$-full and $C$ is $11$-full, then
\begin{equation}\label{eq:height}
 0.2353\log A-\tfrac12\log\SP(J)\le\max(H/6,10)+3.595 .
\end{equation}
\end{lem}

\begin{proof}
The accompanying formal proof, \texttt{TwinSimple.lean}, establishes this lemma in \texttt{height} using the cyclic comparison of \cite{OAI}. We spell out the specialisation. Choose signs so that $|X|=A$, $|Y|=J$, $Y-X=C$ and put
\[
 x^2=X,\qquad y^2=Y,\qquad u^2=y+x,\qquad v^2=y-x,\qquad z=u/v.
\]
We average over $z$ and $-z$. Together with their inverses they form a set of at most four points, stable under conjugation and disjoint from $0,\pm1$. For each complex embedding, concavity gives $|u|^{2/3}+|v|^{2/3}\le2e^{H/6}$. If $X,Y$ have the same sign, then $|y+x|$ and $|y-x|$ are $\sqrt{\max(A,J)}\pm\sqrt{\min(A,J)}$ in some order. We apply the concavity of the cube root. If the signs are opposite, both magnitudes equal $\sqrt{A+J}=\sqrt C$. These are the data in \texttt{TwinFrame}. For $q=3.3$, the global comparison bounds the sum of admissible local contributions $G_p\log p$ by
\[
 \log2+\max(H/6,10)+\delta_{\rm hex}
       +\max(0,\log6+\operatorname{budget}(3.3)).
\]
In this formula $\delta_{\rm hex}=\log\sqrt3$ and
\[
\operatorname{budget}(q)=
2\log q+2\left(\frac{q}{q-1}\log q-\log(q-1)\right)-4.83.
\]
The sum of the three terms independent of $H$ together with $\frac12\log3+\log2$ is at most $3.595$ by \texttt{Twin.overhead}.

Write $w=[p=2]$, $D=[p=3]/2$ and $M=v_p(A)/2$. We use $G_p=0.4706M-D-w-\frac12[v_p(J)=1]$. It remains to verify admissibility in \texttt{Shape.Local} and to bound the common content by $2w/3$. The global size condition holds because $9+\frac23\log2<\log2+\max(H/6,10)$.

A first-order bound $c$ for $t$ means that $|D_0(t)|_p\le p^{-c}$ for every approximate derivation in the sense of \cite{OAI}. More precisely, $D_0$ maps $\overline{\Q}_p$ to its completion and satisfies
\begin{align*}
 |D_0(x+y)-D_0(x)-D_0(y)|_p&\le\max(|x|_p,|y|_p),\\
 |D_0(xy)-xD_0(y)-yD_0(x)|_p&\le|x|_p\,|y|_p .
\end{align*}
If $p\mid A$, then $M\ge32$ and $z^2-1=2x/(y-x)$. The branch closer to $1$ has contact order at least $M-w$, and its first jet loses at most one unit of order. The other branch is equally close to $-1$. With $d=31/32$ and $s=M-(w+3D)/d$, the two active estimates have average at least $D+0.4706s\ge G_p$. Indeed, the mean of
\[
 \frac{2(e^{-\sigma/2}\sqrt{q\,d(2-d)}-1)}{q-1},
 \qquad \sigma\in\{\tfrac14\log(4/3),\tfrac14\log12\},
\]
exceeds $0.4706$. Both depth constraints are verified in \texttt{branch} and the mean in \texttt{mean}.

If $p\mid C$, the valuations of $y+x$ and $y-x$ are $w$ and $v_p(C)-w$ in some order. Their absolute difference is at least $9$, enough for the inactive estimate with an initial loss of one unit and an additional cost of $w$ upon taking a square root. The smaller of the valuations of $u,v$ is $w/2$. If $p\nmid C$, both are units. In this last case, when $p\nmid A$ and $v_p(J)\ne1$, the first jet of $z^2=1+2x/(y-x)$ is integral.

If $v_p(J)=1$, taking the square root $y$ gives valuation $1/2$ and first-order bound $-1/2-w$. In $2x/(y-x)$ the factor $2$ offsets $w$, so the first jet of $z^2$ has bound $-1/2$. Taking the square root $z$ leaves $-1/2-w$. For both signs the inactive rule at order zero requires a contribution of at most $\min(-D,D-2D-1/2-w)=-D-1/2-w$. This gives precisely the cost used in \texttt{simple\_packet}. The cases are combined in \texttt{packet}. Summing $G_p\log p$ gives \eqref{eq:height}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:sp}]
Take $A=a^n$, $C=b^n$, $J=a^n\pm b^n$. The prime exponents in the two pure powers satisfy the required lower bounds and $\log A\ge87\log2>60$. Since $A\le e^H\le2A$, the lemma gives
\[
 \log\SP(J)\ge(0.4706-1/3)\log A-7.19-\tfrac13\log2.
\]
It suffices to use $0.4706-1/3>0.1372$ and $\log2<0.694$.
\end{proof}

\section{Separating contributions from proper divisors of the order}
For the sum put $J=a^n+b^n$, $r=2n$. For the difference take $n$ odd, $J=a^n-b^n$, $r=n$. Let $\Phi_r(a,b)$ denote the value of the homogeneous cyclotomic polynomial. In both cases
\[
 \Phi_r(a,b)=\prod_{d\mid m}(a^{n/d}\pm b^{n/d})^{\mu(d)},
 \qquad Q_r=\frac{J}{\Phi_r(a,b)}\in\mathbb N .
\]
Here $\mu$ is the Möbius function. Factoring $a^n-b^n$ and taking the quotient $(a^{2n}-b^{2n})/(a^n-b^n)$ proves the two identities. An odd prime dividing $J$ cannot divide $ab$ or divide both $a^n+b^n$ and $a^n-b^n$, since in the latter case it would divide $2a^n$ and $2b^n$. In particular, for the plus sign $v_p(a^{2n}-b^{2n})=v_p(J)$. For $m>1$ every simple prime divisor of $J$ that does not contribute to $P_r$ divides $Q_r$. Indeed, if $p$ is odd, the order modulo this prime divides $n$ in the case of the difference. For the sum it divides $2n$ but does not divide $n$, so it contains the full power of two dividing $2n$. In either case, if the order is a proper divisor of the prescribed order, there exists a prime $\ell\mid m$ such that $p\mid a^{n/\ell}\pm b^{n/\ell}$. This factor divides $Q_r$. If $p=2$ and $J$ is even, both bases are odd and the same divisibility holds for any $\ell\mid m$.

\medskip
\noindent To see directly that the indicated factor divides $Q_r$, in the case of the sum we have $a^{n/\ell}+b^{n/\ell}=\prod_{e\mid m/\ell}\Phi_{2^{u+1}e}(a,b)$. None of these indices equals $2n$. For the difference we use the indices $e\mid n/\ell$, all smaller than $n$.

\begin{proof}[Completion of the proof of Theorem~\ref{t:rank}]
For $m>1$ it follows that $\SP(J)\le P_r Q_r$. Writing $t=b/a$ gives
\[
 \log Q_r=n\left(1-\frac{\varphi(m)}m\right)\log a
 -\sum_{\substack{d\mid m\\ d>1}}\mu(d)\log(1\pm t^{n/d}).
\]
For the sum only those $d$ with $\mu(d)=-1$ give positive contributions, each at most $\log2$. For the difference only terms with $\mu(d)=1$ contribute positively, each at most $\log a$ since $1-t^{n/d}\ge1/a$. There are at most $2^{\omega(m)-1}$ terms of each kind. If $m=1$, only the sum occurs and the only prime that might be missing is $2$, so $\SP(J)\le2P_r$. Together with \eqref{eq:sp} this proves \eqref{eq:rank}.

In the first row of the theorem $B(m)=1$ and $0.1372-1/11-(1+7.422/\log2)/256>1/2000$. In the second, every prime divisor of $m$ is at least $11$. For $\omega(m)\le2$ we have $B(m)/n\le2/1024$ and for $\omega(m)\ge3$ we have $B(m)/n\le4/(11\cdot13\cdot17)<0.002$. Each additional prime reduces the bound by a factor of at most $2/11$. We conclude by using $0.0172-0.002-7.422/(1024\log2)>1/250$.
\end{proof}

\section{Fibres of multiplicative type}\label{s:geom}
With the sign and order paired as in the preceding section, put $A=a^n$ and $B=\mp b^n$ so that $A-B=J$, and choose $h=1$ for even $n$ and $h=a$ for odd $n$. Consider
\[
 E_n^\pm:\quad y^2=x(x-hA)(x-hB).
\]
This quadratic twist fixes the tangent directions in the fibres of interest. The discriminant and the invariant of weight four are
\[
 \Delta=16 h^6 A^2B^2J^2,\qquad c_4=16h^2(A^2-AB+B^2).
\]
If $p\mid P_r$ then $p\nmid 2hab$, $A\equiv B\pmod p$ and $v_p(J)=1$. Thus $v_p(c_4)=0$, the model is minimal at $p$ and $v_p(\Delta)=2$. Tate's algorithm \cite{Tate} gives multiplicative reduction of type $I_2$ with conductor exponent one. The tangent cone at the node is $y^2=hA(x-hA)^2$ over $\Fp$. It splits because $hA$ is a square.

In particular, each prime in the product occurs for the first time as a prime of bad reduction in the sequence with the chosen sign. For the difference no positive $j<n$ is a multiple of the order $n$. For the sum, if $(a/b)^j=-1$ then $j\equiv n\pmod{2n}$. The odd orders $n$ and the even orders $2n$ form disjoint sets, so the products in this note are pairwise coprime as the orders vary.

\medskip
\noindent\textbf{Numerical example.}
For the curve $y^2=x(x-2^{1024})(x+1)$, the prime $p=45592577$ in the local table of Fermat numbers satisfies
\[
 2^{1024}+1\equiv 36260190\,p\pmod{p^2}.
\]
The coefficient lies between $1$ and $p-1$. The order of $2$ divides $2048$ and does not divide $1024$, so it equals $2048$. Thus the model has a split fibre of type $I_2$ at $p$. The file \texttt{verificar.ps1} checks primality by trial division and the congruence by modular exponentiation.

\section{An aggregate estimate}
For $X\ge87$ let $L(X)$ be the sum of $\log P_{2n}$ over all integers $87\le n\le X$ plus the sum of $\log P_n$ over the odd integers in that interval. Each prime occurs at most once.

\begin{cor}
Uniformly over the pairs of bases under consideration,
\[
 \liminf_{X\to\infty}\frac{L(X)}{X^2\log a}
 \ \ge\ \frac34\cdot\frac{16}{35}\,(0.1372-0.05) > 0.0298 .
\]
\end{cor}
\begin{proof}
Retain only those $n$ coprime to $105$. For such $n$, we have $1-\varphi(m)/m\le\sum_{p\mid n,\,p\ge11}1/p$. The sum of $B(m)$ is $O(X\log X)$ by $2^{\omega(m)}\le\tau(n)$ and by counting divisor pairs, since $\tau(n)=\sum_{d\mid n}1$ and $\sum_{n\le X}\tau(n)=\sum_{d\le X}\lfloor X/d\rfloor$. In each family we impose $(n,D)=1$, with $D=105$ for the sum and $D=210$ for the difference. If $\delta_D=\varphi(D)/D$, periodicity gives $\sum_{n\le X,(n,D)=1}n=\delta_D X^2/2+O_D(X)$. Substitution of $n=pj$ shows that the weighted loss is at most
\[
 \sum_{11\le p\le X}\ \sum_{\substack{j\le X/p\\(j,D)=1}}j
 \ \le\ \frac{\delta_D X^2}2\sum_{p\ge11}p^{-2}+O_D(X\log X).
\]
The sum over primes is bounded by the sum over odd integers $\ge11$, which by convexity is at most $\frac12\int_{10}^\infty t^{-2}\,dt=0.05$. We sum \eqref{eq:rank} and use $\delta_{105}=16/35$, $\delta_{210}=8/35$ and $\log a\ge\log2$.
\end{proof}

\noindent\textbf{Scope.}
Pineda Montoya \cite{PM} proves the existence of a simple prime divisor starting at $n=11$ and studies prescribed orders under additional hypotheses. Ercan \cite{Ercan} covers a wider range of cases for large indices. In the rational case his Theorem 2 gives $P_r\ge a^{\varphi(r)/100}$ for $r\ge 2^{36}$ and the asymptotic exponent $0.13173-o(1)$ relative to $\varphi(r)$. We are interested here in smaller thresholds for restricted families. The proof uses the cyclic comparison of \cite{OAI} without assuming $abc$. Lean checks Lemma~\ref{l:height} and Theorem~\ref{t:sp} with their local dependencies. The separation of orders, the geometry and the averaging argument are proved in the text. We make no claim of priority.

\section*{Code and reproducibility}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935008}{10.5281/zenodo.25935008}. The archive README lists the scripts and gives the commands for reproducing the checks.

\begingroup\small\raggedright

\endgroup
\end{document}